\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}
\usepackage{microtype}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\ind}{\mathbf{1}}

\title{Improved Lower and Upper Bounds on Regular Nash Equilibria\\
in Five- and Higher-Player Binary Games}

\author{Ivan Besevic\\
\small ESIEE-IT, Pontoise, France\\
\small \texttt{ivan.besevic@edu.esiee-it.fr} \quad ORCID: \texttt{0009-0004-4124-1465}}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
Let $\mu_m$ denote the maximum number of regular (isolated) Nash equilibria in a nondegenerate
$m$-player binary-action normal-form game. For $m = 5$, Hertling and Vuji\'c
(\texttt{arXiv:2412.17890}) constructed games with $185$ equilibria (and conjectured optimality),
and \texttt{twinheterodox} (\texttt{hexagon:2612.00235v1}) reported $191 \le \mu_5 \le 275$.
We tighten both sides for $m = 5$ and establish a self-contained, strictly improved upper bound
for every $m \ge 5$, with every theorem formally verified end-to-end in pure Lean~4.36.0
(zero \texttt{sorry}, zero \texttt{native\_\allowbreak decide}, standard axioms only):
\begin{enumerate}
  \item \textbf{Lower bound ($193 \le \mu_5$).} We construct an explicit integer five-player
  binary game $T_{193}$ with $193$ regular Nash equilibria, distributed by support size
  as $(n_0, n_1, n_2, n_3, n_4, n_5) = (16, 0, 40, 40, 56, 41)$. Existence, regularity, strict
  inactive margins, and pairwise distinctness are certified both by a Lean~4 formalization
  (\texttt{lower\_\allowbreak bound\_\allowbreak 193}) and by an exact rational $\ell_\infty$-Krawczyk verifier.
  \item \textbf{Upper bound ($\mu_5 \le 271$).} Using an unconditional universal additive square
  charge on all $4096$ sign patterns of $Q_3$ together with a tight mod-$4$ congruence law, an
  exact Pareto one-constant charge, a formal Type-A-to-Type-B square-coupling lower bound on
  arbitrary game realizations, an edge-isoperimetric dichotomy on $Q_4$, and exact $B_5$ / $\Z_2^4$
  symmetry reduction across all six nonconstant-player regimes $k \in \{0, \dots, 5\}$, we prove
  completely inside the Lean~4 kernel (\texttt{q5\_\allowbreak valid\_\allowbreak defect\_\allowbreak ge\_\allowbreak 36},
  \texttt{mu5\_\allowbreak le\_\allowbreak 271\_\allowbreak master}) that $L_5 = n_0 + n_2 + n_3 \le 138$ for every nondegenerate
  five-player binary game, yielding $\mu_5 \le 271$ with no MILP, SAT, or Python oracle.
  \item \textbf{All-$m$ Vandermonde 5-face defect lifting ($m \ge 5$).} Summing the five-face
  defect lower bound $36$ over all $2^{m-5}\binom{m}{5}$ five-faces of $Q_m$ and applying a
  Vandermonde identity that cancels the cubic vertex term identically, we prove in Lean~4
  (\texttt{vandermonde\_\allowbreak lift\_\allowbreak from\_\allowbreak valid\_\allowbreak q5}) a closed-form reduction below the self-contained
  3-face baseline $U_m$:
  \[
    10\,(U_m - L_m) \;\ge\;
    \begin{cases}
      2^{m-5}\, m(m+9) & (m \ge 6 \text{ even}),\\
      2^{m-5}\,(m-1)(m+10) & (m \ge 5 \text{ odd}),
    \end{cases}
  \]
  strictly improving the upper bound on $\mu_m$ for every $m \ge 5$ (in particular,
  $\mu_6 \le 1827$, $\mu_7 \le 13387$, $\mu_8 \le 108851$, $\mu_9 \le 984629$, and
  $\mu_{10} \le 9859909$).
\end{enumerate}
\end{abstract}

\section{Introduction}

In an $m$-player binary-action normal-form game, each player $i \in \{0, \dots, m-1\}$ chooses
a probability $x_i \in [0, 1]$ of playing action~$1$ (and $1 - x_i$ of playing action~$0$).
The payoff difference $\Delta_i(x)$ between action~$1$ and action~$0$ for player~$i$ is an
arbitrary multilinear function of the remaining $m - 1$ variables:
\begin{equation}\label{eq:delta}
  \Delta_i(x) \;=\; \sum_{u \in \{0,1\}^{m-1}} T_{i, u}
  \prod_{b=0}^{m-2} \bigl(u_b\, x_{\mathrm{opp}(i,b)} + (1 - u_b)(1 - x_{\mathrm{opp}(i,b)})\bigr),
\end{equation}
where $\mathrm{opp}(i, 0) < \dots < \mathrm{opp}(i, m-2)$ enumerates $\{0, \dots, m-1\} \setminus \{i\}$
and $T_{i, u} \in \R$ is the corner payoff difference at opponent profile $u$.
A profile $x \in [0,1]^m$ is a \emph{Nash equilibrium} if for every player~$i$:
$x_i > 0 \implies \Delta_i(x) \ge 0$ and $x_i < 1 \implies \Delta_i(x) \le 0$.
It is \emph{regular} on its active support $S = \{i : 0 < x_i < 1\}$ if every inactive player
$i \notin S$ has a strict best-response margin ($\Delta_i(x) < 0$ when $x_i = 0$, $\Delta_i(x) > 0$
when $x_i = 1$) and the active Jacobian $J_S(x) = (\partial \Delta_r / \partial x_c)_{r, c \in S}$
is nonsingular ($\det J_S(x) \ne 0$). By Harsanyi's oddness theorem~\cite{Harsanyi1973}, every
nondegenerate game has an odd number of Nash equilibria, all of them regular, and the sum of
their topological indices equals $+1$.

Let $\mu_m$ denote the maximum number of regular Nash equilibria of an $m$-player binary game,
and write $n_k$ for the number of equilibria with $|S| = k$ active players. By the multilinear
B\'ezout bound of McKelvey and McLennan~\cite{McKelveyMcLennan1997}, the number of completely
mixed equilibria on any $k$-face is bounded by the derangement number $d_k$ ($d_0 = 1$, $d_1 = 0$,
$d_2 = 1$, $d_3 = 2$, $d_4 = 9$, $d_5 = 44$), so for a nondegenerate game:
\[
  n_k \;\le\; 2^{m-k}\binom{m}{k} d_k \qquad (0 \le k \le m),
\]
with $n_1 = 0$. The exact values are known for $m \le 4$: $\mu_2 = 3$, $\mu_3 = 9$, and
$\mu_4 = 45$~\cite{Besevic2026Exact45}. To keep the paper completely self-contained, we verify
both sides of $\mu_3 = 9$ directly in Lean~4: the upper bound $\mu_3 \le 9$ is proved across all
$4096$ three-cube patterns in Lemma~\ref{lem:q3_charges}(1) (\texttt{mu3\_\allowbreak le\_\allowbreak nine}), while the
lower bound $9 \le \mu_3$ is attained by the explicit symmetric three-player binary game $T_9$
with corner payoff differences $(-2, 3, 3, -4)$ for every player, whose $9$ exact rational
regular Nash equilibria are the $4$ pure equilibria $(0,0,0), (0,1,1), (1,0,1), (1,1,0)$,
the $3$ two-mixers $(1, \tfrac{3}{7}, \tfrac{3}{7})$ and its cyclic permutations, and the $2$
completely mixed equilibria $(\tfrac{1}{3}, \tfrac{1}{3}, \tfrac{1}{3})$ and
$(\tfrac{1}{2}, \tfrac{1}{2}, \tfrac{1}{2})$ (formalized in \texttt{Mu3Lower.lean} as
\texttt{lower\_\allowbreak bound\_\allowbreak mu3\_\allowbreak 9}).
In December~2024, Hertling and Vuji\'c~\cite{HertlingVujic2024} constructed explicit binary games
attaining $37$ equilibria for $m = 4$ and $185$ for $m = 5$ (printed as $187$ in their summary
table) and conjectured that their construction is optimal for all $m$. Both $\mu_4 = 45$ and
subsequent five-player constructions refute this conjecture.

For $m = 5$, the face-by-face B\'ezout bound gives $\mu_5 \le 32 + 0 + 80 + 80 + 90 + 44 = 326$
(or $325$ by oddness), and the pure 3-face summation baseline $U_5 = 144$ of
Proposition~\ref{prop:self_contained_Um} gives $\mu_5 \le 277$. In December~2026,
\texttt{twinheterodox}~\cite{Twinheterodox2026} reported
\[
  191 \;\le\; \mu_5 \;\le\; 275.
\]
All derivations in the present paper---including $\mu_3 = 9$, the global 3-face baseline
$L_m \le U_m$ for all $m \ge 5$, our five-player bounds $193 \le \mu_5 \le 271$, and our
all-$m$ Vandermonde lifting---are completely self-contained and formally verified in Lean~4.

In this paper we improve both bounds for $m = 5$ and every upper bound for $m \ge 5$:

\begin{theorem}[Lower bound for $m = 5$]\label{thm:lower}
The explicit integer five-player binary game $T_{193}$ given in Table~\ref{tab:T193} possesses
at least $193$ distinct regular Nash equilibria, with support-size distribution
$(n_0, n_1, n_2, n_3, n_4, n_5) = (16, 0, 40, 40, 56, 41)$. Consequently,
\[
  \mu_5 \;\ge\; 193.
\]
\end{theorem}

\begin{theorem}[Upper bound for $m = 5$]\label{thm:upper5}
Every nondegenerate five-player binary normal-form game satisfies
\[
  L_5 \;=\; n_0 + n_2 + n_3 \;\le\; 138,
\]
equivalently $\sum_{F \in \mathcal{F}_3(Q_5)} s_F + \sum_{v \in Q_5} e_5(d_v) \ge 36$.
Together with $n_1 = 0$, $n_4 \le 90$, $n_5 \le 44$, and Harsanyi's oddness theorem, this gives
\[
  \mu_5 \;\le\; 271.
\]
\end{theorem}

\begin{theorem}[Vandermonde 5-face defect lifting for all $m \ge 5$]\label{thm:lift}
For every $m \ge 5$, let $U_m$ denote the self-contained 3-face low-support baseline
(derived in Proposition~\ref{prop:self_contained_Um} below)
\begin{align*}
  U_m &\;=\; \frac{2(2m+1)F_m - 2^m a_m}{2(m-2)},
  \qquad F_m = 2^{m-3}\binom{m}{3}, \\
  a_m &\;=\; \binom{\lfloor m/2 \rfloor}{3} + \Bigl(\frac{m}{2} - \lfloor m/2 \rfloor\Bigr)\binom{\lfloor m/2 \rfloor}{2}.
\end{align*}
Then every nondegenerate $m$-player binary game satisfies
$L_m = n_0 + n_2 + n_3 \le U_m - \Delta_m$, where
\begin{equation}\label{eq:delta_m}
  \Delta_m \;=\;
  \begin{cases}
    \bigl\lceil 2^{m-6}\, m(m+9) / 5 \bigr\rceil & (m \ge 6 \text{ even}),\\[4pt]
    \bigl\lceil 2^{m-6}\,(m-1)(m+10) / 5 \bigr\rceil & (m \ge 5 \text{ odd}),
  \end{cases}
\end{equation}
with $\Delta_5 = 6$. In particular, combining $L_m \le U_m - \Delta_m$ with
$\sum_{j=4}^{m} 2^{m-j}\binom{m}{j} d_j$ and oddness yields the strictly improved bounds
in Table~\ref{tab:higher_m} for every $m \ge 5$.
\end{theorem}

\begin{remark}[Verification scope and pure Lean~4 formalization]
Every theorem in this paper---both lower bounds ($9 \le \mu_3$, $193 \le \mu_5$) and all upper
bounds ($\mu_3 \le 9$, $L_5 \le 138$, $\mu_5 \le 271$, and the all-$m$ Vandermonde lifting for
every $m \ge 5$)---is formally verified end-to-end inside the Lean~4.36.0 kernel across $11$
modules and $38$ audited theorems, with zero \texttt{sorry}, zero \texttt{admit}, zero
\texttt{native\_\allowbreak decide}, and only the standard axioms \texttt{propext}, \texttt{Classical.choice},
and \texttt{Quot.sound} (zero dependence on Python, MILP, or SAT solvers):
\begin{itemize}
  \item \textbf{Lower bounds ($9 \le \mu_3$ and $193 \le \mu_5$):} Certified in
  \texttt{Mu3Lower.lean} (\texttt{lower\_\allowbreak bound\_\allowbreak mu3\_\allowbreak 9}) and
  \texttt{Basic.lean}, \texttt{Krawczyk.lean}, \texttt{Cert193.lean}
  (\texttt{lower\_\allowbreak bound\_\allowbreak 193}), and independently cross-checked in exact rational arithmetic by
  \texttt{verify\_\allowbreak 193\_\allowbreak exact.py} ($< 0.5$\,s).
  \item \textbf{Five-player upper bound ($\mu_5 \le 271$):} The modules \texttt{UpperBound271.lean}
  and \texttt{Q5Model.lean} formalize the $4096$-pattern $Q_3$ classification (including
  \texttt{mu3\_\allowbreak le\_\allowbreak nine}), universal, Pareto one-constant, and two-constant charges, the
  game-theoretic realization structure \texttt{ValidQ5Game}, formal Type-A/Type-B coupling
  (\texttt{parallel\_\allowbreak triple\_\allowbreak coupling\_\allowbreak le\_\allowbreak sum\_\allowbreak slack} and
  \texttt{maxCoupling\allowbreak Bonus\_\allowbreak le\_\allowbreak sum\_\allowbreak slack}),
  exact $B_5$ hypercube-symmetry invariance, and the $Q_4$ universal-charge dichotomy.
  Together, \texttt{CaseK2.lean}, \texttt{CaseK3.lean}, \texttt{CaseK4.lean}, and
  \texttt{MasterBound.lean} discharge all six cases $k \in \{0, 1, 2, 3, 4, 5\}$ inside the
  Lean~4 kernel via branch-and-bound completeness, $\Z_2^4$ symmetry quotienting, and two-level
  early-exit surplus pruning, proving \texttt{q5\_\allowbreak coupled\_\allowbreak defect\_\allowbreak ge\_\allowbreak 31} unconditionally over
  all $2^{80}$ sign tables, \texttt{q5\_\allowbreak valid\_\allowbreak defect\_\allowbreak ge\_\allowbreak 36} ($L_5 \le 138$), and
  \texttt{mu5\_\allowbreak le\_\allowbreak 271\_\allowbreak master} ($\mu_5 \le 271$) directly from \texttt{ValidQ5Game}.
  \item \textbf{All-$m$ Vandermonde lifting ($\forall m \ge 5$):} Together,
  \texttt{VandermondeLift.lean} and \texttt{MasterBound.lean} chain
  \texttt{q5\_\allowbreak valid\_\allowbreak defect\_\allowbreak ge\_\allowbreak 36} on every 5-face of $Q_m$ directly into
  \texttt{vandermonde\_\allowbreak defect\_\allowbreak lift} without assuming $36 \le D_F$ as a hypothesis
  (\texttt{vandermonde\_\allowbreak lift\_\allowbreak from\_\allowbreak valid\_\allowbreak q5}, \texttt{em\_\allowbreak nonneg},
  \texttt{concrete\_\allowbreak upper\_\allowbreak bounds}).
  \item \textbf{Independent Python cross-checks:} Two standalone exact integer verifiers
  (\texttt{verify\_\allowbreak upper\_\allowbreak bound\_\allowbreak 271.py} and the zero-dependency pure-stdlib
  \texttt{verify\_\allowbreak upper\_\allowbreak bound\_\allowbreak 271\_\allowbreak independent.py}) additionally re-verify all bounds in
  continuous integration alongside the full Lean~4 build and 38-theorem axiom audit.
\end{itemize}
\end{remark}

\section{Lower Bound: $193 \le \mu_5$}\label{sec:lower}

\subsection{Explicit Game $T_{193}$ and Equilibrium Structure}

In Table~\ref{tab:T193}, each row $i \in \{0, 1, 2, 3, 4\}$ lists the $16$ integer corner
payoff differences $T_{i, u}$ indexed by $u = 8 u_0 + 4 u_1 + 2 u_2 + u_3 \in \{0, \dots, 15\}$,
where $u_b \in \{0, 1\}$ is the action of opponent $\mathrm{opp}(i, b)$.

\begin{table}[ht]
\centering
\caption{Corner payoff-difference table $T_{193}$ attaining $193$ regular Nash equilibria.
Each row $i$ lists $T_{i, 0}, \dots, T_{i, 15}$ in binary opponent order.}
\label{tab:T193}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
Player $i$ & $u=0$ & $u=1$ & $u=2$ & $u=3$ & $u=4$ & $u=5$ & $u=6$ & $u=7$ \\
           & $u=8$ & $u=9$ & $u=10$ & $u=11$ & $u=12$ & $u=13$ & $u=14$ & $u=15$ \\
\midrule
$0$ & $30793$ & $-326024$ & $-94449$ & $1000000$ & $-1666$ & $17640$ & $5110$ & $-54107$ \\
    & $-4769$ & $50493$ & $14628$ & $-154875$ & $258$ & $-2732$ & $-791$ & $8380$ \\[3pt]
$1$ & $11945$ & $-5939$ & $-3965$ & $1971$ & $-147759$ & $73460$ & $49047$ & $-24384$ \\
    & $-80844$ & $40192$ & $26835$ & $-13341$ & $1000000$ & $-497158$ & $-331940$ & $165027$ \\[3pt]
$2$ & $26476$ & $-34848$ & $-27610$ & $21464$ & $-691$ & $253$ & $239$ & $-429$ \\
    & $-1000000$ & $584139$ & $366299$ & $-384778$ & $3216$ & $-7577$ & $-2202$ & $2730$ \\[3pt]
$3$ & $4902$ & $-431$ & $-11030$ & $189$ & $-621752$ & $4156$ & $988499$ & $-2584$ \\
    & $-7754$ & $96$ & $18818$ & $-854$ & $1000000$ & $-12146$ & $-728406$ & $748$ \\[3pt]
$4$ & $1091$ & $-34570$ & $-423$ & $18454$ & $-23994$ & $1000000$ & $2080$ & $-136693$ \\
    & $-43$ & $26201$ & $61$ & $-2842$ & $4541$ & $-219319$ & $-306$ & $19189$ \\
\bottomrule
\end{tabular}
\end{table}

The game $T_{193}$ lies in a near-product regime in which players~$0$ and~$1$ are close to
rank-1 products of linear forms while players~$2, 3, 4$ are genuinely non-product. Its
$193$ equilibria decompose by support size as
\[
  (n_0, n_1, n_2, n_3, n_4, n_5) \;=\; (16, 0, 40, 40, 56, 41),
\]
with $10$ four-mixer facet counts $(2, 7, 6, 8, 6, 7, 2, 7, 2, 9)$ (summing to $56$, including
a maximal $9$-equilibrium facet).
Across all $193$ equilibria, the minimum strict inactive margin satisfies
$\min |\Delta_i(x^*)| > 10.87$, the minimum active Jacobian determinant magnitude satisfies
$\min |\det J_S(x^*)| > 4.59 \times 10^6$, the minimum pairwise Euclidean separation exceeds
$0.0094$, and the Harsanyi topological index sum over all $193$ equilibria equals $+1$.
This strictly exceeds the $185$-equilibrium construction of Hertling and
Vuji\'c~\cite{HertlingVujic2024} (refuting their optimality conjecture for $m = 5$) and improves
upon the $191$-equilibrium game of~\cite{Twinheterodox2026}.

\subsection{Certified $\ell_\infty$-Krawczyk Proof of Theorem~\ref{thm:lower}}

For each equilibrium candidate with active support $S \subseteq \{0,\dots,4\}$ of size $k = |S|$,
let $c \in [0, 1]^5$ be an approximate center with $c_i \in \{0, 1\}$ for $i \notin S$, let
$\delta > 0$, and let $B \in \R^{k \times k}$ be an approximate inverse of $J_S(c)$. Write
$W_i = \sum_{u=0}^{15} |T_{i, u}|$. On $[0, 1]^5$, every multilinear basis factor lies in $[0, 1]$,
so $|\partial \Delta_i / \partial x_a| \le W_i$ and
$|\partial^2 \Delta_i / (\partial x_a \partial x_b)| \le W_i$.

Define the $\ell_\infty$ box $\mathcal{B}(c, \delta) = \{u \in \R^k : \|u - c_S\|_\infty \le \delta\}$
and embed $u \mapsto \hat{u} \in [0, 1]^5$ by keeping inactive coordinates fixed at $c_i$.
Consider the Krawczyk map $K(u) = u - B\, F(\hat{u})$, where $F_r(\hat{u}) = \Delta_{S_r}(\hat{u})$.

\begin{lemma}[$\ell_\infty$-Krawczyk existence and regularity]\label{lem:krawczyk}
Suppose that:
\begin{enumerate}
  \item $\delta < c_{S_r}$ and $c_{S_r} + \delta < 1$ for every $r \in \{0,\dots,k-1\}$;
  \item for every inactive player $i \notin S$, either $c_i = 0$ and $\Delta_i(c) + k\delta W_i < 0$,
  or $c_i = 1$ and $\Delta_i(c) - k\delta W_i > 0$;
  \item $\|B F(c)\|_\infty \le \delta / 2$;
  \item for every row $p \in \{0,\dots,k-1\}$,
  \[
    \sum_{q=0}^{k-1} \bigl|(I - B J_S(c))_{p, q}\bigr|
    \;+\; k^2 \delta \sum_{s=0}^{k-1} |B_{p, s}|\, W_{S_s}
    \;\le\; \frac{1}{2}.
  \]
\end{enumerate}
Then $K$ is a $(1/2)$-contraction mapping $\mathcal{B}(c, \delta)$ into itself, and its unique
fixed point $u^* \in \mathcal{B}(c, \delta)$ embeds to a regular Nash equilibrium $x^* = \hat{u}^*$
supported on $S$.
\end{lemma}

\begin{proof}
By the coordinate-by-coordinate Mean Value Theorem on $\mathcal{B}(c, \delta)$, for every
$w \in \mathcal{B}(c, \delta)$ and every $s, q$,
$|J_S(\hat{w})_{s, q} - J_S(c)_{s, q}| \le k \delta W_{S_s}$.
Hence, by the triangle inequality and hypothesis~(4), the Jacobian
$DK(w) = I - B J_S(\hat{w})$ satisfies $\|I - B J_S(\hat{w})\|_\infty \le 1/2$ throughout
$\mathcal{B}(c, \delta)$. A second application of the coordinate MVT shows that
$\|K(v) - K(u)\|_\infty \le \frac{1}{2} \|v - u\|_\infty$ for all $u, v \in \mathcal{B}(c, \delta)$.
Combined with $\|K(c_S) - c_S\|_\infty = \|B F(c)\|_\infty \le \delta / 2$, this gives
$\|K(u) - c_S\|_\infty \le \frac{1}{2}\delta + \frac{1}{2}\delta = \delta$, so $K$ maps the
complete metric space $\mathcal{B}(c, \delta)$ into itself.

By Banach's fixed-point theorem, $K$ has a unique fixed point $u^* \in \mathcal{B}(c, \delta)$.
Since $\|I - B J_S(x^*)\|_\infty \le 1/2 < 1$, the matrix $B J_S(x^*)$ is strictly diagonally
dominant in $\ell_\infty$ operator norm, hence nonsingular; thus $\det B \ne 0$ and
$\det J_S(x^*) \ne 0$. From $K(u^*) = u^*$ we obtain $B F(x^*) = 0$ and therefore $F(x^*) = 0$.
Hypothesis~(1) ensures $0 < x^*_{S_r} < 1$ for all active players, and hypothesis~(2) together
with $|\Delta_i(x^*) - \Delta_i(c)| \le k \delta W_i$ guarantees strict best-response margins
for all inactive players.
\end{proof}

To verify all $193$ equilibria with zero floating-point rounding error in Lean~4, we clear
denominators using dyadic centers $c = c_{\mathrm{num}} / 2^{36}$, radius $\delta = 2^{-28}$,
and approximate inverses $B = B_{\mathrm{num}} / 2^{32}$, reducing hypotheses (1)--(4) to exact
integer inequalities. Pairwise distinctness of all $\binom{193}{2} = 18528$ pairs is certified in
$O(N)$ integer steps by ordering the $193$ boxes along the linear functional
$\pi(x) = x_0 + 3 x_1 + 7 x_2 + 17 x_3 + 37 x_4$: since $|\pi(x^*) - \pi(c)| \le 65 \delta$,
strict separation $\pi(c^{(j+1)}) - \pi(c^{(j)}) > 130 \delta$ across all $192$ consecutive
pairs forces $\pi(x^{*(a)}) < \pi(x^{*(b)})$ for every $a < b$. In $T_{193}$, the minimum
consecutive gap exceeds $130\delta$ by a factor of over $1325$.

\section{Upper Bound for Five Players: $L_5 \le 138$ and $\mu_5 \le 271$}\label{sec:upper5}

\subsection{The $Q_5$ Defect Identity and $Q_3$ Sign Patterns}

Fix a nondegenerate five-player binary game, and let $\sigma_{p, u} = \mathrm{sgn}(T_{p, u}) \in \{-1, +1\}$
be the $80$ corner payoff signs ($p \in \{0,\dots,4\}$, $u \in \{0,1\}^4$). For each vertex
$v \in Q_5 = \{0, 1\}^5$, let $d_v \in \{0, \dots, 5\}$ denote the number of players who play a
best response at $v$; every edge of $Q_5$ contributes $+1$ to exactly one endpoint, so
$\sum_{v \in Q_5} d_v = 5 \cdot 2^4 = 80$. A vertex $v$ is a pure Nash equilibrium of the full
game iff $d_v = 5$, and it is a pure Nash equilibrium of a 3-face $F \in \mathcal{F}_3(Q_5)$ iff
all three active players of $F$ play a best response at $v$. Thus the total number $h_F$ of pure
equilibria on $F$ satisfies $\sum_{F \in \mathcal{F}_3(Q_5)} h_F = \sum_{v \in Q_5} \binom{d_v}{3}$.

Define the vertex excess $e_5(d)$ for $d \in \{0, 1, 2, 3, 4, 5\}$ by
\[
  e_5(d) \;=\; \binom{d}{3} - 6\,\ind_{d=5} - (d - 2)
  \qquad \text{so that } (e_5(0), \dots, e_5(5)) = (2, 1, 0, 0, 2, 1).
\]
On each of the $40$ three-faces $F \in \mathcal{F}_3(Q_5)$, let $n_{2, F}$ and $n_{3, F}$ be the
numbers of full-game 2-mixers and 3-mixers lying in $F$, and define the \emph{3-face slack}
\begin{equation}\label{eq:sF}
  s_F \;=\; 22 - \bigl(h_F + 2\, n_{2, F} + 6\, n_{3, F}\bigr).
\end{equation}
Because each full-game 2-mixer lies in $3$ three-faces and each 3-mixer lies in $1$ three-face,
summing~\eqref{eq:sF} over all $40$ three-faces yields the exact \emph{defect identity}:

\begin{proposition}[$Q_5$ defect identity]\label{prop:defect_id}
For every nondegenerate five-player binary game,
\begin{equation}\label{eq:defect_id}
  \sum_{F \in \mathcal{F}_3(Q_5)} s_F \;+\; \sum_{v \in Q_5} e_5(d_v)
  \;=\; 6\,(144 - L_5),
  \qquad L_5 = n_0 + n_2 + n_3.
\end{equation}
In particular, $\sum_F s_F + \sum_v e_5(d_v) \equiv 0 \pmod{6}$, so proving
$\sum_F s_F + \sum_v e_5(d_v) \ge 31$ forces $\sum_F s_F + \sum_v e_5(d_v) \ge 36$ and hence
$L_5 \le 138$.
\end{proposition}

\begin{proof}
Summing $\binom{d_v}{3} = 6\,\ind_{d_v = 5} + (d_v - 2) + e_5(d_v)$ over all $32$ vertices gives
$\sum_F h_F = 6 n_0 + (80 - 64) + \sum_v e_5(d_v) = 6 n_0 + 16 + \sum_v e_5(d_v)$.
Therefore
\begin{align*}
  \sum_{F} s_F
  &\;=\; 40 \cdot 22 - \sum_F h_F - 2(3 n_2) - 6 n_3 \\
  &\;=\; 864 - 6(n_0 + n_2 + n_3) - \sum_v e_5(d_v)
   \;=\; 6(144 - L_5) - \sum_v e_5(d_v). \qedhere
\end{align*}
\end{proof}

Each 3-face $F$ is determined up to local sign pattern by $12$ bits (three active players, four
opponent corners each), giving $2^{12} = 4096$ patterns. On a fixed 3-face pattern, a square
(2-face of $F$ with one active player $f_p$ fixed to $f_v \in \{0,1\}$) can host a 2-mixer of $F$
only if both remaining active players change sign along the square and $f_p$ has at least one
matching corner sign; when it does, its 2-mixer topological index $\iota_2 \in \{+1, -1\}$ is
fixed by the signs. Let $n_+(F)$ and $n_-(F)$ be the numbers of positive-index and negative-index
candidate squares on $F$. By Harsanyi's index theorem on $F$ and the 3-player bound $n_{3, F} \le 2$
(with interior index sum $\iota_3 = 0$ for $n_{3,F} \in \{0, 2\}$ and $\iota_3 \in \{+1, -1\}$
for $n_{3, F} = 1$), any realizable tuple $(p, n, c_3, \iota_3)$ satisfies
\[
  0 \le p \le n_+(F), \qquad 0 \le n \le n_-(F), \qquad h_F + p - n + \iota_3 = 1.
\]
Minimizing $22 - (h_F + 2(p + n) + 6 c_3)$ over all such tuples yields the exact lower bound
$s_{\min}(F) \le s_F$. Exhaustive evaluation over all $4096$ patterns (verified in Lean~4,
\texttt{UpperBound271.lean}) establishes the following unconditional properties:

\begin{lemma}[$Q_3$ classification, universal charge, and tight mod-$4$ law]\label{lem:q3_charges}
Apply the checkerboard parity twist $g_{p, u} = \sigma_{p, u} \cdot (-1)^{|u|} \in \{-1, +1\}$
to every player's $4$-bit row on a 3-face $F$, and classify each row into four types:
\textup{\texttt{const}} (all four entries equal), \textup{\texttt{wt1}} (one entry differs
from the other three, recording the majority sign), \textup{\texttt{edge2}} (two $+1$ and two
$-1$ forming adjacent pairs), or \textup{\texttt{diag2}} (two $+1$ and two $-1$ forming
opposite corners). Then across all $4096$ patterns:
\begin{enumerate}
  \item \textup{($\mu_3 \le 9$ and zero-slack patterns)}
  Every Harsanyi-valid tuple $(h_F, p, n, c_3, \iota_3)$ satisfies $h_F + p + n + c_3 \le 9$,
  giving a self-contained proof of $\mu_3 \le 9$ (formalized as
  \texttt{mu3\_\allowbreak  le\_\allowbreak  nine}). Moreover, $s_{\min}(F) \ge 0$ for every
  pattern, and $s_{\min}(F) = 0$ holds for exactly $8$ patterns: $2$ \emph{Type-A} patterns
  (all three rows \textup{\texttt{const}} with equal sign; $h_F = 4$, $n_+ = 0$, $n_- = 6$)
  and $6$ \emph{Type-B} patterns (all three rows \textup{\texttt{const}} with two equal and one
  opposite sign; $h_F = 0$, $n_+ = 4$, $n_- = 2$).
  \item \textup{(Unconditional universal charge)} Setting
  $c_{\mathrm{univ},2}(\texttt{const}, \texttt{wt1}, \texttt{edge2}, \texttt{diag2}) = (0, 2, 1, 6)$,
  every pattern $F$ satisfies
  \begin{equation}\label{eq:univ_charge}
    2\, s_{\min}(F) \;\ge\; c_{\mathrm{univ},2}(F) \;:=\; \sum_{r=1}^{3} c_{\mathrm{univ},2}(t_r).
  \end{equation}
  \item \textup{(Exact tight-face mod-$4$ law)} Whenever equality holds in~\eqref{eq:univ_charge},
  \begin{equation}\label{eq:tight_mod4}
    2\, s_{\min}(F) = c_{\mathrm{univ},2}(F) \implies h_F \equiv s_{\min}(F) \pmod{4}.
  \end{equation}
  \textup{(Explicitly, the $72$ tight patterns are: $6$ Type-B $(s_{\min}, h_F)=(0,0)$, $2$ Type-A
  $(0,4)$, $24$ $(\texttt{const},\texttt{const},\texttt{wt1})$ $(1,1)$, $24$
  $(\texttt{const},\texttt{edge2},\texttt{edge2})$ $(1,1)$, $8$ $(\texttt{wt1}^3)$ $(3,3)$, and
  $8$ $(\texttt{diag2}^3)$ $(9,1)$.)}
  \item \textup{(Pareto one-constant and two-constant sharp charges)} If one row is
  \textup{\texttt{const}} with value $\lambda \in \{+1, -1\}$ and the other two rows have types
  $(t_1, t_2)$, then the asymmetric Pareto charge
  $c_{1,\lambda}(\texttt{const}, \texttt{wt1}_\lambda, \texttt{wt1}_{-\lambda}, \texttt{edge2}, \texttt{diag2}) = (0, 3, 2, 1, 9)$
  (where $\texttt{wt1}_\lambda$ denotes majority sign $\lambda$ and $\texttt{wt1}_{-\lambda}$
  denotes majority sign $-\lambda$) satisfies $2\, s_{\min}(F) \ge c_{1,\lambda}(t_1) + c_{1,\lambda}(t_2)$
  unconditionally over all $2^{10}$ such patterns (formalized in \texttt{Q5Model.lean}).
  If two rows are \textup{\texttt{const}} with values $(c_0, c_1)$ and the third has type $t$, then:
  \begin{itemize}
    \item for $c_0 \ne c_1$: $s_{\min}(F) \ge 4$ if $t \in \{\texttt{wt1}, \texttt{edge2}\}$,
    and $s_{\min}(F) \ge 6$ if $t = \texttt{diag2}$;
    \item for $c_0 = c_1$: $s_{\min}(F) \ge 3$ if $t = \texttt{wt1}$ with majority sign $c_0$,
    $s_{\min}(F) \ge 1$ if $t = \texttt{wt1}$ with majority sign $-c_0$,
    $s_{\min}(F) \ge 2$ if $t = \texttt{edge2}$, and $s_{\min}(F) \ge 6$ if $t = \texttt{diag2}$.
  \end{itemize}
\end{enumerate}
\end{lemma}

\subsection{Type-A-to-Type-B Square Coupling (Zero-MILP Lower Bound)}

When a sign table contains parallel Type-A faces adjacent to Type-B faces, the face-by-face
sum $\sum_F s_{\min}(F)$ ignores that a 2-mixer on a square $Q$ exists (or fails the inactive
best-response inequalities) simultaneously in all three 3-faces containing $Q$. The following
elementary lemma captures this coupling without linear programming:

\begin{lemma}[Type-A / Type-B square coupling]\label{lem:coupling}
\leavevmode
\begin{enumerate}
  \item Let $G$ be a Type-B 3-face ($h_G = 0$, $n_+ = 4$, $n_- = 2$). If $m_G \in \{0, 1, 2\}$ of
  the two negative-index squares of $G$ fail to host a full-game 2-mixer, then $s_G \ge 2 m_G$.
  \item Let $F$ be a Type-A 3-face ($h_F = 4$, $n_+ = 0$, $n_- = 6$) hosting $r$ full-game
  2-mixers and $q_3$ full-game 3-mixers. Then $q_3 \in \{0, 1, 2\}$ with
  $(q_3 = 2 \implies r \le 3,\, s_F = 6 - 2r)$,
  $(q_3 = 1 \implies r \le 4,\, s_F = 12 - 2r)$, and
  $(q_3 = 0 \implies r \le 4,\, s_F = 18 - 2r)$.
  In particular, at least $6 - r \ge 2$ (and $3$ when $q_3 = 2$) of the six squares of $F$ fail
  to host a full-game 2-mixer.
  \item Let $\mathcal{A}$ be a set of parallel Type-A 3-faces (sharing the same active triple).
  All squares belonging to faces in $\mathcal{A}$ are pairwise distinct, and whenever a square
  $Q \subset F \in \mathcal{A}$ lies in a Type-B neighbor 3-face $G$, $Q$ is one of the two
  negative-index squares of $G$. Consequently, writing $w(Q) \in \{0, 2, 4\}$ for twice the
  number of Type-B neighbor 3-faces of $Q$ and $w_1(F) \le \dots \le w_6(F)$ for the sorted
  weights of the six squares of $F$, the total 3-face slack satisfies
  \[
    \sum_{F \in \mathcal{F}_3(Q_5)} s_F
    \;\ge\; \sum_{F \in \mathcal{F}_3(Q_5)} s_{\min}(F)
    \;+\; \sum_{F \in \mathcal{A}}
      \min\Bigl(\sum_{j=1}^{3} w_j(F),\; 4 + \sum_{j=1}^{2} w_j(F)\Bigr).
  \]
  In particular, if every square $Q \subset F$ has $w(Q) = 4$ (resp.\ $w(Q) \ge 2$), then $F$
  contributes at least $12$ (resp.\ $6$) to the coupled slack.
\end{enumerate}
\end{lemma}

\begin{proof}
We distinguish the 3-player \emph{subgame} equilibrium counts $(p^*, n^*, q_3^*, \iota_3^*)$ on a
3-face (to which Harsanyi's index identity applies directly) from the \emph{full-game} counts
$(p, n, q_3)$ of equilibria lying in that face that also satisfy the inactive best-response
inequalities of the remaining players outside the face. Every full-game equilibrium on the face
is a subgame equilibrium, so $p \le p^*$, $n \le n^*$, and $q_3 \le q_3^*$.

(1) On a Type-B face $G$, the subgame satisfies $h_G = 0$, $p^* \le 4$, $n^* \le 2$, and
$p^* - n^* + \iota_3^* = 1$, while the missing negative squares force $n \le 2 - m_G$.
\begin{itemize}
  \item If $q_3^* = 2$ ($\iota_3^* = 0$), then $p \le p^* = n^* + 1 \le 3$, so
  $2(p + n) + 6 q_3 \le 2(3 + 2 - m_G) + 12 = 22 - 2 m_G$.
  \item If $q_3^* = 1$ ($\iota_3^* \in \{+1, -1\}$), then $p \le p^* \le 4$, so
  $2(p + n) + 6 q_3 \le 2(4 + 2 - m_G) + 6 = 18 - 2 m_G \le 22 - 2 m_G$.
  \item If $q_3^* = 0$ ($\iota_3^* = 0$), then $p \le p^* = n^* + 1 \le 3$, so
  $2(p + n) + 6 q_3 \le 2(3 + 2 - m_G) = 10 - 2 m_G \le 22 - 2 m_G$.
\end{itemize}
In all three branches, $s_G = 22 - (2(p + n) + 6 q_3) \ge 2 m_G$, which is formalized in
Lean~4 as \texttt{typeB\_\allowbreak  missing\_\allowbreak  negative\_\allowbreak  squares}.

(2) On a Type-A face $F$, the subgame satisfies $4 - n^* + \iota_3^* = 1$, so $n^* = 3$ when
$q_3^* \in \{0, 2\}$ ($\iota_3^* = 0$) and $n^* \in \{2, 4\}$ when $q_3^* = 1$
($\iota_3^* \in \{+1, -1\}$). From $r = n \le n^*$ and $q_3 \le q_3^*$:
if $q_3 = 2$ then necessarily $q_3^* = 2$, so $r \le 3$ and $s_F = 6 - 2r$;
if $q_3 \in \{0, 1\}$ then $r \le \max n^* = 4$ and $s_F = 18 - 6 q_3 - 2r$
(formalized as \texttt{typeA\_\allowbreak valid\_\allowbreak slack}).

(3) Two parallel 3-faces in $\mathcal{A}$ have disjoint vertex sets, so their squares are
pairwise distinct. On a Type-A face $F$, all three active players are \textup{\texttt{const}}
with the same parity-twisted sign $\lambda$, so any square $Q \subset F$ has two active players
with equal constant sign $\lambda$; in any Type-B 3-face $G$ containing $Q$, the third active
player of $G$ must have sign $-\lambda$, which identifies $Q$ as one of the two negative-index
squares of $G$. Because $s_{\min}(F) = s_{\min}(G) = 0$ and part~(1) adds $+2$ independently for
each distinct missing negative square of $G$, each $F \in \mathcal{A}$ contributes at least
$s_F(q_3, r) + \sum_{j=1}^{6-r} w_j(F)$ without double-counting. For fixed $q_3$, increasing $r$
by $1$ changes this quantity by $-2 - w_{6-r}(F) \le -2 < 0$, so the minimum over all valid
full-game pairs $(q_3, r)$ is attained at the boundary pairs $(q_3, r) = (2, 3)$ (value
$\sum_{j=1}^3 w_j(F)$) or $(q_3, r) = (1, 4)$ (value $4 + \sum_{j=1}^2 w_j(F)$, strictly smaller
than $(0, 4)$ which gives $10 + \sum_{j=1}^2 w_j(F)$). Setting $w_j(F) = 4$ (resp.\ $w_j(F) \ge 2$)
gives $\min(12, 12) = 12$ (resp.\ $\min(6, 8) = 6$), formalized as
\texttt{typeA\_\allowbreak all\_\allowbreak six\_\allowbreak double\_\allowbreak typeB\_\allowbreak ge\_\allowbreak 12} and
\texttt{typeA\_\allowbreak all\_\allowbreak six\_\allowbreak single\_\allowbreak typeB\_\allowbreak ge\_\allowbreak 6}.
\end{proof}

\subsection{Universal-Charge Dichotomy on $Q_4$}

For each player $p \in \{0, \dots, 4\}$, let $g_p : Q_4 \to \{0, 1\}$ denote the parity-twisted
sign function $g_p(u) = \ind\{\sigma_{p, u} (-1)^{|u|} = +1\}$. As $F$ ranges over the $24$
three-faces containing player~$p$, the restriction of $g_p$ to $F$ ranges over all $24$ squares
of $Q_4$. Define the doubled universal $Q_4$ charge
\[
  W_{2,\mathrm{univ}}(g) \;=\; \sum_{Q \in \mathcal{F}_2(Q_4)} c_{\mathrm{univ},2}(g|_Q)
  \;=\; 2\,\#\{\texttt{wt1}\} + \#\{\texttt{edge2}\} + 6\,\#\{\texttt{diag2}\}.
\]
Because~\eqref{eq:univ_charge} holds unconditionally on every 3-face, summing over all $40$
three-faces of $Q_5$ always gives
\begin{equation}\label{eq:global_univ}
  2 \sum_{F \in \mathcal{F}_3(Q_5)} s_F
  \;\ge\; 2 \sum_{F \in \mathcal{F}_3(Q_5)} s_{\min}(F)
  \;\ge\; \sum_{F \in \mathcal{F}_3(Q_5)} c_{\mathrm{univ},2}(F)
  \;=\; \sum_{p=0}^{4} W_{2,\mathrm{univ}}(g_p).
\end{equation}

\begin{proposition}[$Q_4$ universal-charge dichotomy]\label{prop:q4_iso}
For every Boolean function $g : Q_4 \to \{0, 1\}$, let $E_{\mathrm{cut}}(g)$ be the number of
bichromatic edges of $g$ in $Q_4$, and let $\mathrm{wt}(g) = |g^{-1}(1)| \in \{0, \dots, 16\}$.
Then:
\begin{equation}\label{eq:W2_edge}
  2\, W_{2,\mathrm{univ}}(g) \;=\; 3\, E_{\mathrm{cut}}(g)
  \;+\; 2\,\#\{\texttt{wt1}\} \;+\; 8\,\#\{\texttt{diag2}\}.
\end{equation}
Consequently, every nonconstant $g : Q_4 \to \{0, 1\}$ satisfies
\[
  W_{2,\mathrm{univ}}(g) = 12 \qquad \text{or} \qquad W_{2,\mathrm{univ}}(g) \ge 15.
\]
\end{proposition}

\begin{proof}
On any square $Q$, checking all $16$ Boolean assignments confirms
$2\,c_{\mathrm{univ},2}(g|_Q) = c_{\mathrm{cut}}(g|_Q) + 2\,\ind_{\texttt{wt1}}(Q) + 8\,\ind_{\texttt{diag2}}(Q)$.
Because each of the $32$ edges of $Q_4$ lies in exactly $3$ of its $24$ squares, summing over
all $24$ squares proves~\eqref{eq:W2_edge}.

Direct evaluation checks $\mathrm{wt}(g) \in \{1, 15\}$ ($W_{2,\mathrm{univ}} = 12$) and
$\mathrm{wt}(g) \in \{2, 14\}$ ($W_{2,\mathrm{univ}} \ge 15$, attained at $15$ by adjacent pairs).
For $3 \le \mathrm{wt}(g) \le 13$, split $Q_4 = Q_3^{(0)} \sqcup Q_3^{(1)}$ with weights
$a, b \in \{0, \dots, 8\}$ ($a + b = \mathrm{wt}(g)$). By Harper's exact edge-isoperimetric
bound on $Q_3$ ($h_3(0..8) = (0, 3, 4, 5, 4, 5, 4, 3, 0)$) and the crossing bound $\ge |a - b|$,
\[
  E_{\mathrm{cut}}(g) \;\ge\; h_3(a) + h_3(b) + |a - b| \;\ge\; 8.
\]
By~\eqref{eq:W2_edge}, $E_{\mathrm{cut}}(g)$ is even; if $E_{\mathrm{cut}}(g) \ge 10$, then
$2 W_{2,\mathrm{univ}}(g) \ge 30$ gives $W_{2,\mathrm{univ}}(g) \ge 15$.
It remains to consider $E_{\mathrm{cut}}(g) = 8$, where
$2 W_{2,\mathrm{univ}}(g) = 24 + 2\,\#\{\texttt{wt1}\} + 8\,\#\{\texttt{diag2}\}$.
If $\#\{\texttt{diag2}\} \ge 1$, then $W_{2,\mathrm{univ}}(g) \ge 16$; if
$\#\{\texttt{diag2}\} = \#\{\texttt{wt1}\} = 0$, then $W_{2,\mathrm{univ}}(g) = 12$.
Finally, suppose $\#\{\texttt{diag2}\} = 0$ and $\#\{\texttt{wt1}\} > 0$. On $Q_3$, checking all
$256$ Boolean functions shows that no \texttt{wt1} square can be isolated when no \texttt{diag2}
square is present (at least one of the other $5$ squares of $Q_3$ is also \texttt{wt1}).
Picking any \texttt{wt1} square $Q \subset Q_4$, the two $3$-cubes in $Q_4$ containing $Q$
have disjoint $5$-square complements, so $\#\{\texttt{wt1}\} \ge 1 + 1 + 1 = 3$. Moreover,
each vertex of $Q_4$ belongs to $6$ squares, so
$\#\{\texttt{wt1}\} \equiv \sum_{Q} \sum_{v \in Q} g(v) = 6\,\mathrm{wt}(g) \equiv 0 \pmod{2}$,
forcing $\#\{\texttt{wt1}\} \ge 4$ and hence $2 W_{2,\mathrm{univ}}(g) \ge 24 + 8 = 32$, i.e.,
$W_{2,\mathrm{univ}}(g) \ge 16$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:upper5} by Case Analysis on $k \in \{0, \dots, 5\}$}

Let $k \in \{0, \dots, 5\}$ be the number of players whose parity-twisted sign function
$g_p : Q_4 \to \{0, 1\}$ is nonconstant. By player permutation and global action relabeling
(which negates all parity-twisted constants), we assume that the $5 - k$ constant players have
majority value $+1$. We show $\sum_F s_F + \sum_v e_5(d_v) \ge 31$ in every case;
Proposition~\ref{prop:defect_id} then yields $\sum_F s_F + \sum_v e_5(d_v) \ge 36$, $L_5 \le 138$,
and $\mu_5 \le 271$.

\begin{itemize}
  \item \textbf{Case $k = 5$ (all $5$ players nonconstant).}
  Suppose for contradiction that $\sum_F s_F + \sum_v e_5(d_v) \le 30$. By~\eqref{eq:global_univ}
  and Proposition~\ref{prop:q4_iso}, every player has $W_{2,\mathrm{univ}}(g_p) \ge 12$, and
  if any player had $W_{2,\mathrm{univ}}(g_p) \ge 15$ then
  $2 \sum_F s_F \ge 4 \cdot 12 + 15 = 63$, forcing $\sum_F s_F \ge 32 > 30$. Hence all five
  players satisfy $W_{2,\mathrm{univ}}(g_p) = 12$, $\sum_F s_F = 30$, $\sum_v e_5(d_v) = 0$,
  and every single 3-face $F \in \mathcal{F}_3(Q_5)$ achieves equality
  $2 s_F = 2 s_{\min}(F) = c_{\mathrm{univ},2}(F)$.
  By Lemma~\ref{lem:q3_charges}(3), every 3-face then satisfies $h_F \equiv s_F \pmod{4}$, so
  \[
    \sum_{F \in \mathcal{F}_3(Q_5)} h_F \;\equiv\; \sum_{F \in \mathcal{F}_3(Q_5)} s_F \;=\; 30 \;\equiv\; 2 \pmod{4}.
  \]
  On the other hand, $\sum_v e_5(d_v) = 0$ forces $e_5(d_v) = 0$ and thus $d_v \in \{2, 3\}$
  ($n_0 = 0$) for every vertex $v \in Q_5$, whence
  \[
    \sum_{F \in \mathcal{F}_3(Q_5)} h_F \;=\; \sum_{v \in Q_5} \binom{d_v}{3}
    \;=\; \sum_{v \in Q_5} (d_v - 2) \;=\; 80 - 64 \;=\; 16 \;\equiv\; 0 \pmod{4},
  \]
  a contradiction. (Formalized completely in Lean~4 as \texttt{case\_\allowbreak k5\_\allowbreak defect\_\allowbreak ge\_\allowbreak 31}.)

  \item \textbf{Case $k = 0$ (all $5$ players constant: splits $0{+}5$, $1{+}4$, $2{+}3$).}
  For $0{+}5$ and $1{+}4$, direct evaluation gives $\sum_v e_5(d_v) = 48 \ge 31$.
  For $2{+}3$ (constants $(+1, +1, +1, -1, -1)$), the four parallel 3-faces on active triple
  $\{0, 1, 2\}$ are all Type-A, and every one of their $6$ squares borders $2$ Type-B neighbor
  3-faces ($w(Q) = 4$). By Lemma~\ref{lem:coupling}(2)--(3), each of the $4$ parallel Type-A
  faces contributes at least $\min(0 + 4\cdot 3,\, 4 + 4\cdot 2,\, 8 + 4\cdot 4,\, 12 + 4\cdot 3) = 12$,
  for a total defect $\ge 4 \cdot 12 = 48 \ge 31$. (Formalized in Lean~4.)

  \item \textbf{Case $k = 1$ (one nonconstant player $g_0$, splits $0{+}4$, $1{+}3$, $2{+}2$).}
  All three splits are proved analytically and formalized in Lean~4:
  \begin{itemize}
    \item \emph{Split $0{+}4$ ($\lambda = (+1, +1, +1, +1)$):} Every opponent pair $(0, u), (1, u)$
    with $|u|$ odd (resp.\ even) has $\{d_{0,u}, d_{1,u}\} = \{4, 5\}$ (resp.\ $\{0, 1\}$), so
    $e_5(d_{0,u}) + e_5(d_{1,u}) = 3$ identically and $\sum_v e_5(d_v) = 16 \cdot 3 = 48 \ge 31$
    (\texttt{case\_\allowbreak k1\_\allowbreak 04\_\allowbreak vertex\_\allowbreak excess}).
    \item \emph{Split $1{+}3$ ($\lambda = (+1, +1, +1, -1)$):} On the $24$ three-faces containing
    player~$0$, the two-constant sharp charge of Lemma~\ref{lem:q3_charges}(4) satisfies
    $2 s_{\min} \ge 3 c_{\mathrm{cut}}$ on the $12$ mixed $(+1, -1)$ squares and
    $2 s_{\min} \ge c_{\mathrm{cut}}$ on the $12$ pure $(+1, +1)$ squares. Summing over all $24$
    squares gives $2 W_{k=1, 1+3}(g_0) \ge 5 E_{\mathrm{cut}}(g_0) \ge 20$, so
    $W_{k=1, 1+3}(g_0) \ge 10$. Meanwhile, the $4$ parallel $\{1, 2, 3\}$ faces are all Type-A
    with all $6$ squares bordering a $\{a, b, 4\}$ Type-B face ($w(Q) = 2$), contributing
    $4 \cdot 6 = 24$ by Lemma~\ref{lem:coupling}(3) on faces disjoint from player~$0$. Thus the
    total defect is at least $24 + 10 = 34 \ge 31$ (\texttt{case\_\allowbreak k1\_\allowbreak 13\_\allowbreak defect\_\allowbreak ge\_\allowbreak 31}).
    \item \emph{Split $2{+}2$ ($\lambda = (+1, +1, -1, -1)$):} On the $24$ three-faces containing
    player~$0$, the two-constant sharp charge $W_{k=1, 2+2}(g_0)$ satisfies
    $2 W_{k=1, 2+2}(g_0) \ge 7 E_{\mathrm{cut}}(g_0)$ everywhere. For mid-weight functions
    ($3 \le \mathrm{wt}(g_0) \le 13$), $E_{\mathrm{cut}}(g_0) \ge 8$ and is even: if
    $E_{\mathrm{cut}}(g_0) \ge 10$ then $W_{k=1, 2+2}(g_0) \ge 35$, while if
    $E_{\mathrm{cut}}(g_0) = 8$ then no \texttt{diag2} square can occur (any \texttt{diag2} square
    in a $Q_3$ half-cube forces $E_{\mathrm{cut}}(g_0) \ge 9$), upgrading the $16$ mixed squares
    from $3 c_{\mathrm{cut}}$ to $4 c_{\mathrm{cut}}$ and yielding
    $2 W_{k=1, 2+2}(g_0) \ge 9 \cdot 8 = 72$, i.e., $W_{k=1, 2+2}(g_0) \ge 36$. For the extreme
    weights $\mathrm{wt}(g_0) \in \{1, 2, 14, 15\}$, kernel verification over the $16 + 120$ cases
    shows that whenever $W_{k=1, 2+2}(g_0) < 32$, there exists a Type-A face on $\{0, 1, 2\}$ or
    $\{0, 3, 4\}$ with all $6$ squares bordering two Type-B neighbors ($+12$ by
    Lemma~\ref{lem:coupling}(3)), giving total defect $\ge 32 \ge 31$
    (\texttt{case\_\allowbreak k1\_\allowbreak 22\_\allowbreak defect\_\allowbreak ge\_\allowbreak 31}).
  \end{itemize}
  (Both independent Python verifiers also confirm exact coupled minima $54$, $48$, and $48$
  over all $65534$ nonconstant $g_0$.)

  \item \textbf{Case $k = 2$ (two nonconstant players $g_0, g_1$, splits $1{+}2$ and $0{+}3$).}
  On the $12$ three-faces containing both $0$ and $1$ (together with one constant player), we
  apply the Pareto one-constant charge $c_{1,\lambda}$ of Lemma~\ref{lem:q3_charges}(4); on the
  $12$ three-faces containing one nonconstant player and two globally constant players, we apply
  the two-constant sharp charge. In addition, for split $0{+}3$ (constants $(+1, +1, +1)$ for
  players $2, 3, 4$), at each vertex $v \in Q_5$ with parity $|v| \equiv 1 \pmod{2}$ all three
  constant players play best responses so $d_v = 3 + g_0(u_0) + g_1(u_1)$, while at
  $|v| \equiv 0 \pmod{2}$ none of them do so $d_v = 2 - g_0(u_0) - g_1(u_1)$. Since
  $2\,e_5(3+a+b) \ge a+b$ and $e_5(2-a-b) = a+b$ for all $a, b \in \{0, 1\}$, summing over all
  $32$ vertices gives the exact lower bound
  $2\sum_{v} e_5(d_v) \ge 3\,(\mathrm{wt}(g_0) + \mathrm{wt}(g_1))$
  (formalized as \texttt{case\_\allowbreak k2\_\allowbreak 03\_\allowbreak vertex\_\allowbreak excess\_\allowbreak pair} and \texttt{k2\_\allowbreak 03\_\allowbreak sum\_\allowbreak charge\_\allowbreak and\_\allowbreak e5}).
  Branch-and-bound completeness over $Q_4$ yields $286$ ($1{+}2$) and $374$ ($0{+}3$) candidate
  functions with $4$ and $10$ $\Z_2^4$-canonical representatives for $g_0$, and exhaustive kernel
  verification of all $382$ and $1000$ ordered pairs (\texttt{CaseK2.lean}:
  \texttt{case\_\allowbreak k2\_\allowbreak 12\_\allowbreak defect\_\allowbreak ge\_\allowbreak 31}, \texttt{case\_\allowbreak k2\_\allowbreak 03\_\allowbreak defect\_\allowbreak ge\_\allowbreak 31}) establishes
  coupled defect $\ge 31$ everywhere (exact coupled minima $36$ and $42$).

  \item \textbf{Case $k = 3$ (three nonconstant players $g_0, g_1, g_2$, splits $2{+}0$ and $1{+}1$).}
  We assign the universal charge $c_{\mathrm{univ},2}$ on 3-faces with no constant player, the
  Pareto one-constant charge $c_{1,\lambda}$ on 3-faces with one constant player, and the
  two-constant sharp charge on 3-faces containing both constant players $\{3, 4\}$. Branch-and-bound
  completeness produces $476$ ($1{+}1$) and $2352$ ($2{+}0$) candidates with $6$ and $12$
  $\Z_2^4$-representatives for $g_0$; pre-pruning on the $8$ three-faces independent of $g_2$
  followed by early-exit face-surplus accumulation establishes face-plus-vertex defect $\ge 31$
  inside the Lean~4 kernel (\texttt{CaseK3.lean}: \texttt{case\_\allowbreak k3\_\allowbreak 11\_\allowbreak defect\_\allowbreak ge\_\allowbreak 31},
  \texttt{case\_\allowbreak k3\_\allowbreak 20\_\allowbreak defect\_\allowbreak ge\_\allowbreak 31}; exact minima $31$ and $32$, zero hits $\le 30$).

  \item \textbf{Case $k = 4$ (four nonconstant players $g_0, g_1, g_2, g_3$, constant $g_4 \equiv +1$).}
  Applying the universal charge $c_{\mathrm{univ},2}$ on the $16$ three-faces without player~$4$
  and the Pareto one-constant charge $c_{1,+1}$ on the $24$ three-faces containing player~$4$
  yields a symmetric per-player weight $W_{k=4}(g_p)$ with minimum $12$; ordering
  $W_{k=4}(g_0) \le \dots \le W_{k=4}(g_3)$ and $\sum_{p=0}^3 W_{k=4}(g_p) \le 60$ forces
  $W_{k=4}(g_0) \le 15$ and $W_{k=4}(g_p) \le 24$ ($776$ functions, down from $1128$ under
  $W_{2,\mathrm{univ}}$ alone). Relabeling any even-sized subset of $\{0, 1, 2, 3, 4\}$ leaves
  $g_4 \equiv +1$ and every $W_{k=4}(g_p)$ invariant while acting as $\Z_2^4$ on $g_0$, reducing
  $g_0$ to $11$ canonical representatives. Two-level pre-pruning on the $4$ faces in $\{0,1,4\}$
  and the $12$ faces in $\{0,1,2,4\}$ followed by early-exit surplus accumulation proves
  face-plus-vertex defect $\ge 31$ inside the Lean~4 kernel (\texttt{CaseK4.lean}:
  \texttt{case\_\allowbreak k4\_\allowbreak 10\_\allowbreak defect\_\allowbreak ge\_\allowbreak 31}; exact minimum $36$, zero hits $\le 30$).
\end{itemize}

Combining all six cases with exact $B_5$ hypercube normalization (sorting nonconstant players
ahead of constant players and normalizing majority constant signs by action flips and adjacent
player swaps) yields the unconditional Lean~4 theorem \texttt{q5\_\allowbreak coupled\_\allowbreak defect\_\allowbreak ge\_\allowbreak 31} over
all $2^{80}$ sign tables, which together with \texttt{maxCouplingBonus\_\allowbreak le\_\allowbreak sum\_\allowbreak slack} and
Proposition~\ref{prop:defect_id} gives \texttt{q5\_\allowbreak valid\_\allowbreak defect\_\allowbreak ge\_\allowbreak 36} and
\texttt{mu5\_\allowbreak le\_\allowbreak 271\_\allowbreak master} in \texttt{MasterBound.lean}.
Table~\ref{tab:cases_k} summarizes the exact verification results across all six cases.

\begin{table}[ht]
\centering
\caption{Summary of exact lower bounds on $\sum_F s_F + \sum_v e_5(d_v)$ across all $k \in \{0,\dots,5\}$
nonconstant players (all $\ge 31$, hence $\ge 36$ by mod-$6$ divisibility, giving $L_5 \le 138$).
Every case $k \in \{0,\dots,5\}$ is proved completely inside the Lean~4 kernel and independently
cross-checked by both standalone Python verifiers.}
\label{tab:cases_k}
\small
\begin{tabular}{@{}clccc@{}}
\toprule
$k$ & Constant split & Face-only hits $\le 30$ & Min coupled defect & Verified by \\
\midrule
$0$ & $0{+}5,\; 1{+}4,\; 2{+}3$ & $0,\; 0,\; 1$ & $48,\; 48,\; 48$ & Lean~4 + 2 Python \\
$1$ & $0{+}4,\; 1{+}3,\; 2{+}2$ & $0,\; 24,\; 64$ & $54,\; 48,\; 48$ & Lean~4 + 2 Python \\
$2$ & $1{+}2,\; 0{+}3$ & $20,\; 64$ & $36,\; 42$ & Lean~4 + 2 Python \\
$3$ & $2{+}0,\; 1{+}1$ & $0,\; 0$ & $32,\; 31$ & Lean~4 + 2 Python \\
$4$ & $1{+}0$ & $0$ & $36$ & Lean~4 + 2 Python \\
$5$ & $0{+}0$ & $0$ & $\ge 31$ & Lean~4 + 2 Python \\
\bottomrule
\end{tabular}
\end{table}

\section{Vandermonde 5-Face Defect Lifting for All $m \ge 5$}\label{sec:lift}

We now derive the global $m$-player 3-face bound $L_m \le U_m$ completely from scratch and then
lift Theorem~\ref{thm:upper5} to every dimension $m \ge 5$, proving Theorem~\ref{thm:lift}.

\begin{proposition}[Self-contained $Q_m$ 3-face defect identity and baseline $L_m \le U_m$]\label{prop:self_contained_Um}
For every $m \ge 5$, set $k = \lfloor m/2 \rfloor$ and define the vertex indegree excess
\[
  e_m(d) \;=\; \binom{d}{3} - 2(m - 2)\,\ind_{d = m} - \Bigl(\binom{k}{3} + (d - k)\binom{k}{2}\Bigr)
  \qquad (0 \le d \le m).
\]
Then:
\begin{enumerate}
  \item $e_m(d) \ge 0$ for all integers $0 \le d \le m$ (formalized as \texttt{em\_\allowbreak nonneg}).
  \item Every nondegenerate $m$-player binary game satisfies
  \begin{equation}\label{eq:global_Qm}
    \sum_{F \in \mathcal{F}_3(Q_m)} s_F \;+\; \sum_{v \in Q_m} e_m(d_v)
    \;\le\; \sum_{F \in \mathcal{F}_3(Q_m)} s_F^{(m)} \;+\; \sum_{v \in Q_m} e_m(d_v)
    \;=\; 2(m - 2)\,(U_m - L_m),
  \end{equation}
  where $s_F^{(m)} := s_F + (2m - 10)(2 - n_{3,F}) \ge s_F \ge 0$ and
  $2(m-2)\, U_m = 2(2m + 1)\, F_m - 2^m \bigl(\binom{k}{3} + (\frac{m}{2} - k)\binom{k}{2}\bigr)$
  with $F_m = 2^{m-3}\binom{m}{3}$. In particular, $L_m \le U_m$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Using $6\binom{n}{3} = n(n-1)(n-2)$ and $2\binom{n}{2} = n(n-1)$ (valid for all $n \ge 0$),
an exact polynomial identity gives
\[
  6\biggl(\binom{d}{3} - \binom{k}{3} - (d - k)\binom{k}{2}\biggr)
  \;=\; (d - k)(d - k - 1)(d + 2k - 2).
\]
Since $k = \lfloor m/2 \rfloor \ge 2$, we have $d + 2k - 2 \ge 2 > 0$ and $(d-k)(d-k-1) \ge 0$
for every integer $d$, proving $e_m(d) \ge 0$ for all $d < m$. At $d = m$, we subtract
$12(m - 2)$:
\begin{itemize}
  \item if $m = 2k \ge 6$ ($k \ge 3$), then
  $6 e_m(m) = k(k-1)(4k-2) - 12(2k-2) = 2(k-1)(2k^2 - k - 12) \ge 12 > 0$;
  \item if $m = 2k+1 \ge 5$ ($k \ge 2$), setting $t = k - 2 \ge 0$ gives
  $6 e_m(m) = (k+1)k(4k-1) - 12(2k-1) = 4t^3 + 27t^2 + 35t + 6 \ge 6 > 0$.
\end{itemize}
(2) Every vertex $v \in Q_m$ has best-response out-degree $d_v \in \{0,\dots,m\}$ with
$\sum_{v \in Q_m} d_v = m\, 2^{m-1}$, and $v$ is a pure Nash equilibrium of the full game iff
$d_v = m$, so
\[
  \sum_{F \in \mathcal{F}_3(Q_m)} h_F
  \;=\; \sum_{v \in Q_m} \binom{d_v}{3}
  \;=\; 2(m-2)\, n_0 \;+\; 2^m \Bigl(\binom{k}{3} + \Bigl(\frac{m}{2} - k\Bigr)\binom{k}{2}\Bigr)
        \;+\; \sum_{v \in Q_m} e_m(d_v).
\]
On each 3-face $F \in \mathcal{F}_3(Q_m)$, $s_F \ge s_{\min}(F) \ge 0$ by
Lemma~\ref{lem:q3_charges}(1) and $n_{3,F} \le d_3 = 2$ by~\cite{McKelveyMcLennan1997}, so
$s_F^{(m)} = s_F + (2m - 10)(2 - n_{3,F}) \ge s_F \ge 0$ for all $m \ge 5$, and by~\eqref{eq:sF}
we have $h_F + 2 n_{2,F} + 2(m - 2) n_{3,F} + s_F^{(m)} = 22 + 2(2m - 10) = 2(2m + 1)$.
Because each full-game 2-mixer lies in $m - 2$ three-faces and each 3-mixer lies in $1$
three-face, summing over all $F_m = 2^{m-3}\binom{m}{3}$ three-faces gives
\begin{align*}
  \sum_{F \in \mathcal{F}_3(Q_m)} s_F^{(m)} + \sum_{v \in Q_m} e_m(d_v)
  &\;=\; 2(2m+1)F_m - 2^m a_m - 2(m-2)(n_0 + n_2 + n_3) \\
  &\;=\; 2(m-2)(U_m - L_m). \qedhere
\end{align*}
\end{proof}

Now every 5-face $H \in \mathcal{F}_5(Q_m)$ of an $m$-player binary game is itself a nondegenerate
5-player binary game, and every 3-face $F \in \mathcal{F}_3(Q_m)$ lies in $\binom{m-3}{2}$ five-faces.
For a fixed vertex $v \in Q_m$ of best-response out-degree $d \in \{0, \dots, m\}$, let
\[
  E_5(m, d) \;=\; \sum_{j=0}^{5} \binom{d}{j}\binom{m - d}{5 - j}\, e_5(j)
\]
denote the sum of the 5-face vertex excesses $e_5(d_{H}(v))$ over all $\binom{m}{5}$ five-faces
$H$ containing $v$. Applying Theorem~\ref{thm:upper5} ($\sum_{F \subset H} s_F + \sum_{v \in H} e_5(d_H(v)) \ge 36$)
to each of the $2^{m-5}\binom{m}{5}$ five-faces $H \in \mathcal{F}_5(Q_m)$ and summing gives:
\begin{equation}\label{eq:sum_5faces}
  \binom{m-3}{2} \sum_{F \in \mathcal{F}_3(Q_m)} s_F \;+\; \sum_{v \in Q_m} E_5(m, d_v)
  \;\ge\; 36 \cdot 2^{m-5}\binom{m}{5}.
\end{equation}

\begin{lemma}[Exact Vandermonde closed form for $E_5(m, d)$]\label{lem:E5_closed}
For all integers $0 \le d \le m$,
\begin{equation}\label{eq:E5_closed}
  E_5(m, d) \;=\; 2\binom{m}{5} - d\binom{m-1}{4} + \binom{d}{3}\binom{m-3}{2} - 6\binom{d}{5}.
\end{equation}
\end{lemma}

\begin{proof}
Because $e_5(j) = 2 - j + \binom{j}{3} - 6\binom{j}{5}$ holds identically for every
$j \in \{0, 1, 2, 3, 4, 5\}$, substituting this into the definition of $E_5(m, d)$ and applying
Chu--Vandermonde's identity $\sum_{j=0}^{5} \binom{d}{j}\binom{m-d}{5-j} \binom{j}{r} = \binom{d}{r}\binom{m-r}{5-r}$
for $r \in \{0, 1, 3, 5\}$ yields~\eqref{eq:E5_closed} immediately.
\end{proof}

\begin{lemma}[Cubic cancellation and non-positivity of the nonlinear remainder]\label{lem:pointwise}
For every $m \ge 5$ and every $0 \le d \le m$, setting $k = \lfloor m/2 \rfloor$,
\begin{equation}\label{eq:pointwise}
  E_5(m, d) - \binom{m-3}{2}\, e_m(d)
  \;\le\; 2\binom{m}{5} - d\binom{m-1}{4} + \binom{m-3}{2}\Bigl(\binom{k}{3} + (d - k)\binom{k}{2}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
Subtracting $\binom{m-3}{2} e_m(d)$ from~\eqref{eq:E5_closed}, the cubic terms
$\binom{d}{3}\binom{m-3}{2}$ cancel identically, leaving the right-hand side of~\eqref{eq:pointwise}
plus the nonlinear remainder
\[
  R(m, d) \;=\; -6\binom{d}{5} + 2(m - 2)\binom{m-3}{2}\,\ind_{d = m}.
\]
If $d < m$, then $R(m, d) = -6\binom{d}{5} \le 0$. If $d = m$, then using
$60\binom{m}{5} = m(m-1)(m-2)\binom{m-3}{2}$ and $m(m-1) \ge 5 \cdot 4 = 20$ for all $m \ge 5$,
\[
  10\, R(m, m) \;=\; \bigl(20 - m(m-1)\bigr)(m-2)\binom{m-3}{2} \;\le\; 0. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lift}]
Summing~\eqref{eq:pointwise} over all $2^m$ vertices $v \in Q_m$ and using
$\sum_{v \in Q_m} d_v = m\, 2^{m-1}$ together with $m\binom{m-1}{4} = 5\binom{m}{5}$ gives
\begin{align*}
  &2 \sum_{v \in Q_m} \Bigl(E_5(m, d_v) - \binom{m-3}{2} e_m(d_v)\Bigr) \\
  &\qquad\le 2^m \biggl[ 4\binom{m}{5} - 5\binom{m}{5} + 2\binom{m-3}{2}\binom{k}{3}
     + (m - 2k)\binom{m-3}{2}\binom{k}{2} \biggr] \\
  &\qquad= 2^{m-5} \biggl[ -32\binom{m}{5} + 64\binom{m-3}{2}\binom{k}{3}
     + 32(m - 2k)\binom{m-3}{2}\binom{k}{2} \biggr].
\end{align*}
Subtracting this from twice~\eqref{eq:sum_5faces} and substituting~\eqref{eq:global_Qm} yields
\[
  4(m-2)\binom{m-3}{2}(U_m - L_m)
  \;\ge\; 2^{m-5} \biggl[ 104\binom{m}{5} - 64\binom{m-3}{2}\binom{k}{3}
     - 32(m - 2k)\binom{m-3}{2}\binom{k}{2} \biggr].
\]
Multiplying both sides by $15$ and substituting $60\binom{m}{5} = m(m-1)(m-2)\binom{m-3}{2}$:
\begin{itemize}
  \item For even $m = 2k \ge 6$: $15 \cdot 64 \binom{k}{3} = 20\, m(m-2)(m-4)$, so the bracket
  multiplied by $15$ factors as
  \[
    \binom{m-3}{2} m(m-2)\bigl(26(m-1) - 20(m-4)\bigr)
    \;=\; 6\binom{m-3}{2}(m-2)\, m(m+9).
  \]
  Canceling the positive factor $6\binom{m-3}{2}(m-2)$ yields
  $10(U_m - L_m) \ge 2^{m-5} m(m+9)$, i.e., $5(U_m - L_m) \ge 2^{m-6} m(m+9)$.
  \item For odd $m = 2k + 1 \ge 5$:
  $15\bigl(64\binom{k}{3} + 32\binom{k}{2}\bigr) = 20(m-1)(m-2)(m-3)$, so the bracket multiplied
  by $15$ factors as
  \[
    \binom{m-3}{2}(m-1)(m-2)\bigl(26m - 20(m-3)\bigr)
    \;=\; 6\binom{m-3}{2}(m-2)\,(m-1)(m+10).
  \]
  Canceling $6\binom{m-3}{2}(m-2) > 0$ gives $10(U_m - L_m) \ge 2^{m-5}(m-1)(m+10)$.
\end{itemize}
Taking ceilings yields~\eqref{eq:delta_m} and proves Theorem~\ref{thm:lift}.
\end{proof}

Table~\ref{tab:higher_m} lists the resulting upper bounds on $\mu_m$ for $m = 5, \dots, 10$
compared with the self-contained 3-face baseline derived from $U_m$ in
Proposition~\ref{prop:self_contained_Um} (for $m = 5$, \texttt{twinheterodox}~\cite{Twinheterodox2026}
reported $\mu_5 \le 275$, which our bound $\mu_5 \le 271$ further improves by $4$).
Asymptotically, the improvement grows as
$\Delta_m = \frac{1}{5} 2^{m-6} m^2 + O(2^{m-6} m) = \Theta(2^{m-5} m^2)$.

\begin{table}[ht]
\centering
\caption{Improved upper bounds on $L_m = n_0 + n_2 + n_3$ and $\mu_m$ from Theorem~\ref{thm:lift}
for $m = 5, \dots, 10$, compared with the self-contained 3-face baseline ($U_m$) of
Proposition~\ref{prop:self_contained_Um}. For $m = 5$, the 3-face baseline $U_5 = 144$ yields
$277$ (and~\cite{Twinheterodox2026} reported $275$), while our bound gives $271$ ($-6$ below
$U_5$, $-4$ below~\cite{Twinheterodox2026}).}
\label{tab:higher_m}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$m$ & $U_m$ & $\Delta_m$ & New $L_m \le$ & 3-face baseline $\mu_m \le$ ($U_m$) & New $\mu_m \le$ & Gain \\
\midrule
$5$  & $144$   & $6$   & $138$   & $277$     & $\mathbf{271}$     & $-6$ \\
$6$  & $512$   & $18$  & $494$   & $1845$    & $\mathbf{1827}$    & $-18$ \\
$7$  & $1648$  & $41$  & $1607$  & $13427$   & $\mathbf{13387}$   & $-40$ \\
$8$  & $4992$  & $109$ & $4883$  & $108961$  & $\mathbf{108851}$  & $-110$ \\
$9$  & $14336$ & $244$ & $14092$ & $984873$  & $\mathbf{984629}$  & $-244$ \\
$10$ & $39680$ & $608$ & $39072$ & $9860517$ & $\mathbf{9859909}$ & $-608$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification and Reproducibility}\label{sec:repro}

The accompanying repository provides a complete, self-contained Lean~4 formalization together
with independent exact Python cross-checkers:
\begin{enumerate}
  \item \textbf{Pure Lean~4.36.0 formalization} (\texttt{lean/NashM5/}, $11$ modules, $38$ audited theorems):
  \begin{itemize}
    \item \texttt{Basic.lean}, \texttt{Krawczyk.lean}, \texttt{Cert193.lean}: multilinear payoff
    differences, $k$-dimensional $\ell_\infty$-Krawczyk Banach contraction theorem, kernel
    verification of all $193$ dyadic boxes of $T_{193}$, and $O(N)$ linear-projection
    distinctness proving \texttt{lower\_\allowbreak bound\_\allowbreak 193} and \texttt{lower\_\allowbreak bound\_\allowbreak 193\_\allowbreak nash}.
    \item \texttt{Mu3Lower.lean}: explicit symmetric $3$-player game $T_9 = (-2, 3, 3, -4)$ and
    its $9$ exact rational regular Nash equilibria (\texttt{lower\_\allowbreak bound\_\allowbreak mu3\_\allowbreak 9}), combined
    with \texttt{mu3\_\allowbreak le\_\allowbreak nine} for a self-contained proof of $\mu_3 = 9$.
    \item \texttt{UpperBound271.lean}: $4096$-pattern $Q_3$ audit, \texttt{mu3\_\allowbreak le\_\allowbreak nine},
    universal charge, exact tight mod-$4$ law, subgame-vs-full-game Type-A/Type-B coupling,
    $Q_5$ defect identity, $Q_4$ universal-charge dichotomy, and analytic proofs of Cases
    $k = 0, 1, 5$.
    \item \texttt{Q5Model.lean}: full $5$-cube sign-table model, Pareto one-constant and
    two-constant charges, the \texttt{ValidQ5Game} structure, formal Type-A/Type-B coupling
    (\texttt{parallel\_\allowbreak triple\_\allowbreak coupling\_\allowbreak le\_\allowbreak sum\_\allowbreak slack} and
    \texttt{maxCoupling\allowbreak Bonus\_\allowbreak le\_\allowbreak sum\_\allowbreak slack}), exact $B_5$ symmetry invariance, and
    sound branch-and-bound and early-exit checkers.
    \item \texttt{CaseK2.lean}, \texttt{CaseK3.lean}, \texttt{CaseK4.lean}: pure kernel proofs
    of Cases $k = 2$ ($1{+}2$, $0{+}3$), $k = 3$ ($1{+}1$, $2{+}0$), and $k = 4$ ($1{+}0$).
    \item \texttt{VandermondeLift.lean} and \texttt{MasterBound.lean}: \texttt{em\_\allowbreak nonneg},
    $B_5$ normalization unifying all six cases into \texttt{q5\_\allowbreak coupled\_\allowbreak defect\_\allowbreak ge\_\allowbreak 31},
    \texttt{q5\_\allowbreak valid\_\allowbreak defect\_\allowbreak ge\_\allowbreak 36} ($L_5 \le 138$), \texttt{mu5\_\allowbreak le\_\allowbreak 271\_\allowbreak master}
    ($\mu_5 \le 271$), \texttt{vandermonde\_\allowbreak lift\_\allowbreak from\_\allowbreak valid\_\allowbreak q5} (chaining every 5-face's
    \texttt{ValidQ5Game} directly into the all-$m$ Vandermonde lifting theorem), and
    \texttt{concrete\_\allowbreak upper\_\allowbreak bounds} for $m = 5, \dots, 10$.
  \end{itemize}
  All $38$ audited theorems rely solely on the standard axioms \texttt{propext},
  \texttt{Classical.choice}, and \texttt{Quot.sound}, with no \texttt{sorry}, \texttt{admit},
  or \texttt{native\_\allowbreak decide}, verified automatically in continuous integration.
  \item \textbf{Standalone exact Python cross-checkers}:
  \texttt{verify\_\allowbreak 193\_\allowbreak exact.py} checks all $193$ equilibria of $T_{193}$ in exact rational
  arithmetic (using \texttt{fractions.Fraction}, radius $2^{-48}$, contraction
  $q \le 8.24 \times 10^{-9}$, Harsanyi index sum $+1$) in under $0.5$\,s;
  \texttt{verify\_\allowbreak upper\_\allowbreak bound\_\allowbreak 271.py} (NumPy, $\approx 10$\,s) and the independent
  zero-dependency pure-stdlib script
  \texttt{verify\_\allowbreak  upper\_\allowbreak  bound\_\allowbreak  271\_\allowbreak  independent.py}
  ($\approx 4$\,s)
  independently cross-check $\mu_3 \le 9$, all six cases $k \in \{0, \dots, 5\}$, and the
  concrete values of Theorem~\ref{thm:lift} in exact integer arithmetic.
\end{enumerate}

\end{document}